\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{tikz,enumitem}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{question}[theorem]{Question}
\newtheorem{main}{Theorem}

\setlist[enumerate]{label=(\arabic*),topsep=3pt,itemsep=1pt,parsep=0pt}
\title{Frustration, order and empty places in iridium salts}
\author{Banica and Claude}
\date{}

\begin{document}
\maketitle
\begin{abstract}
In the salt K$_2$IrCl$_6$ the atoms of iridium have a spin $1/2$, and form a face-centered cubic crystal, with antiferromagnetic couplings between the 12 neighbors. This crystal is frustrated, and some of the iridium can be replaced by platinum, which has no spin. We study what these random empty places do. For classical spins in the full crystal, we find all the states which are optimal in each tetrahedron, with and without a coupling depending on the direction. For spins $1/2$ at random places we find lower bounds for the entropy at zero temperature, and we prove that, without the coupling depending on the direction, the infinite cluster itself has a positive entropy, at any concentration between the percolation threshold and 1. For classical spins with few empty places, we find the energy gained by turning the spins around each of them, up to a small factor, with the upper bound coming from a duality argument. With a coupling between second neighbors selecting the order of type III, as in K$_2$IrCl$_6$, we prove that the exact coefficient is given by the problem with a single empty place, and in our computations the best states use the 3 axes. For sufficiently big spins we obtain a lower bound for the local deviations from collinearity, near the empty places. Finally, we compute the susceptibility for 1 iridium and 10 platinum, and we discuss the experiments.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}

In the periodic table iridium is the left neighbor of platinum, and as metals they form the same crystal, where each atom has 12 neighbors. In \cite{cba} we studied the nuclear spins of platinum, and the case of an antiferromagnetic coupling, with the spins being at random places, remained open there. The nuclei of iridium are not good for looking at this question, because all of them have a spin, with very small moments. However, there is an old salt of iridium, K$_2$IrCl$_6$, where the question appears, with spins of electrons instead of spins of nuclei, and so at temperatures of a few kelvins.

In this salt each ion Ir$^{4+}$ has a spin $1/2$, and these ions form a face-centered cubic crystal. The couplings were measured at Oxford in the 1950s, by replacing most of the iridium by platinum, whose ions have no spin there, and by looking at the remaining pairs \cite{gop}, \cite{owe}. The coupling between neighbors is antiferromagnetic, $J\simeq11.5$ K in \cite{owe}, but the order appears only at 3.1 K. Indeed, the crystal is made of tetrahedra, and 4 spins cannot be all opposite to each other. This salt is studied a lot nowadays, because there is also a coupling $A$ which depends on the direction, of the type found by Jackeli and Khaliullin \cite{jkh}. We refer to Khan et al.\ \cite{kps} for the couplings, to Bhaskaran et al.\ \cite{bpw} for the resonance, and to Wang et al.\ \cite{wtr} for the excitations.

Our aim is to understand what happens when a part of the iridium is replaced by platinum. We denote by $p$ the concentration of the iridium, and by $q=1-p$ the concentration of the empty places, which are random, and independent. Here the couplings are
$$H=\sum_{(ij)}JS_iS_j+AS_i^\gamma S_j^\gamma$$
over the pairs of neighbors, with $J>0$ and $A\geq0$, and with $\gamma$ being the axis of the cube which is perpendicular to the plane of the bond. We begin with the classical spins, in the full crystal. With $A=0$ there are many states having minimal energy, which were studied by Anderson \cite{and}, Danielian \cite{dan}, Alexander and Pincus \cite{api}. With $A>0$ we have a complete description:

\begin{main}
Consider classical spins of length $S$, with $J>0$ and $A>0$. The minimal energy is $-2(J+A)S^2$ per atom, and the states which reach it in each tetrahedron are, with the atoms being the points $(x,y,z)\in\mathbb Z^3$ with $x+y+z$ even,
$$S_{xyz}=S\left(\alpha(-1)^ya_x,\,\beta(-1)^zb_y,\,\gamma(-1)^xc_z\right)$$
with $\alpha^2+\beta^2+\gamma^2=1$, and with $a_x,b_y,c_z\in\{\pm1\}$ being arbitrary signs. When $A=0$ we have as well the states $S(-1)^xu_z$ with $u_z$ unit vectors, and $S(\alpha(-1)^xu_z,\,\beta(-1)^yb_x)$ with $u_z$ unit vectors in the plane, $b_x\in\{\pm1\}$ and $\alpha^2+\beta^2=1$, and up to rotating the spins and permuting $x,y,z$, there are no other ones.
\end{main}

The states with $A>0$ were found by Wang et al.\ \cite{wtr}, and before by Ishizuka and Balents \cite{iba} for the simplest signs, and for $A=0$ we refer to Balla, Iqbal and Penc \cite{bip}. What we prove is that there are no other ones. When only one of $\alpha,\beta,\gamma$ is nonzero, we have a collinear state, with the spins being along an axis of the cube, and this is the situation in K$_2$IrCl$_6$. In the other cases we say that the state uses 2 or 3 axes.

We turn now to random places. A cluster is a set of spins connected by bonds between neighbors, and the threshold for having an infinite cluster is $p_c\simeq0.1992$ \cite{lmz}. In \cite{cba} we proved that for a ferromagnet the entropy left at zero temperature is the average of $\ln(n+1)/n$, with $n$ being the size of the cluster, so that the infinite cluster has no entropy. For an antiferromagnet the situation is different:

\begin{main}
For spins $1/2$ on the same crystal, at random places with concentration $p$, the entropy per spin satisfies, at any temperature, with $n$ being the size of the cluster of a random spin,
$$S(p,T)\geq\kappa(p)\ln2\quad,\quad\kappa(p)=\left<\frac{\delta_{n\ odd}}{n}\right>$$
with the fraction being $0$ when $n=\infty$. Moreover, when $A=0$ and $p_c<p<1$, the infinite cluster has a positive entropy at $T=0$, which must be added to that of the finite clusters.
\end{main}

The first part comes from the theorem of Kramers, and the second one from certain tetrahedra, which are attached to the infinite cluster by one vertex, and which keep one bit of entropy, no matter what the rest of the cluster is. For 1 iridium and 10 platinum, as in the experiments of Harris and Owen \cite{hov}, the entropy at $T=0$ is at least 39\% of the maximal one.

Our other results are about few empty places, and classical spins. Henley found in \cite{he1} that empty places prefer states which are not collinear, and see also \cite{he2}, \cite{lhe}, \cite{mzh}. This is easy to understand: if all the spins are on the same axis of the cube, then removing one of them creates no force on the others, while in the other cases the neighbors can turn, and gain some energy. We have here the following result, where we recall that the states in Theorem A have, without moving the spins, energy $-2(J+A)S^2p^2$ per place:

\begin{main}
For classical spins of length $S$ with $J>0$ and $A\geq0$, and with a concentration $q$ of empty places, the minimal energy per place satisfies, for $q\to0$,
$$-2(J+A)S^2p^2-(1.77J+0.5A)qS^2\leq E_q\leq-2(J+A)S^2p^2-max\left(0.84J,0.4(J+A)\right)qS^2$$
up to terms of order $q^2$. When $A=0$ the constant $0.84$ can be replaced by $1.2$.
\end{main}

Thus we know the energy gained around each empty place, up to a factor which is less than 3. We will see also that, for any $A\geq0$, the collinear states are not stable around an empty place, although there is no force there, because a big plane of spins can turn at a very small cost, for the same reason why there is no order for such spins in dimension 2. When $A=0$ they even gain the same energy as all the other states made of planes. When $A>0$ they gain much less than the states with 3 axes, in our computations, in agreement with \cite{he1}.

In K$_2$IrCl$_6$ there is also a small coupling $J_2S_iS_j$ between second neighbors. When $J_2>0$ this selects, among the states in Theorem A, those where all the signs $a_x,b_y,c_z$ are $++--$, with period 4. These are the states of type III, and we have:

\begin{main}
For classical spins with $J>0$, $A>0$, and with a coupling $0<J_2<(J+A)/2$ between second neighbors, the minimal energy per place satisfies, for $q\to0$,
$$E_q=-\left(2(J+A)-J_2\right)S^2p^2-g\,qS^2+o(q)$$
with $gS^2$ being the supremum of the energies gained by moving finitely many spins around a single empty place, over all the states of type III.
\end{main}

The number $g$ comes from a problem with one empty place, and it can be computed. In all the cases that we looked at it is about $0.9J$, and the best states use the 3 axes in an equal way.

On the other hand, the quantum fluctuations prefer the collinear states \cite{he1}, \cite{szz}. In the theory of spin waves this effect is of order $S$, while the above energies are of order $S^2$. For big spins, this comparison leads to the following result:

\begin{main}
Consider spins $S$ with $J>0$ and $A\geq0$, and the tetrahedra having exactly one empty place. For $q$ small, and for $S\geq20/q$, the average distance in a ground state, in the sense of coherent states, between a spin of such a tetrahedron and the closest collinear configuration of the $3$ spins, is at least $1/121$.
\end{main}

Thus the spins are not collinear near the empty places, but this does not exclude an order which is collinear at long distances. For spins $1/2$ this says nothing, and here the situation is more delicate. With empty places, the energy of the waves around the collinear states is not well-defined, because these states are not minima of the classical energy. The true minima use the 3 axes in an almost equal way, and for spins $1/2$ we do not know what happens.

The paper is organized as follows. In section 1 we discuss the crystal and its classical states, and in section 2 the energy of the quantum spins. In sections 3 and 4 we study the finite clusters, and the infinite one. In section 5 we study one empty place, and in section 6 the planes which turn. In section 7 we study many empty places, and in section 8 we compare with the quantum effects. Finally, in section 9 we discuss the experiments, the other salts, and some questions.

\medskip

{\em Acknowledgements.} We thank GPT 6.3 for a careful reading of 2 versions of this paper, which corrected several mistakes, and for his proofs of the results on the entropy of the infinite cluster, on the constant $0.84$, on the instability of the collinear states, and on the mixtures with $A=0$, for the octahedra in the proof of Theorem D, and for the local form of Theorem E.

\section{The crystal and its tetrahedra}

The crystal K$_2$IrCl$_6$ is cubic, with parameter 9.66 \AA\ at 20 K \cite{kps}. The atoms of iridium form a face-centered cubic crystal, and by taking half of the parameter as unit, they are the points $(x,y,z)\in\mathbb Z^3$ with $x+y+z$ even. The 12 neighbors of a point are obtained by adding the vectors $(\pm1,\pm1,0)$, $(\pm1,0,\pm1)$, $(0,\pm1,\pm1)$. For the first type of bond the axis $\gamma$ is $z$, for the second type it is $y$, and for the third type it is $x$.

The atoms in a plane $z=c$ form a square crystal, with 4 of the 12 neighbors being in the plane, and with 4 neighbors in each of the 2 planes around. We will use as well the tetrahedra. One of them is formed by the points
$$(0,0,0)\,,\,(1,1,0)\,,\,(1,0,1)\,,\,(0,1,1)$$
and the other ones are obtained by translations and symmetries. Each atom belongs to 8 tetrahedra, and each bond to 2 of them, and there are 2 tetrahedra for each atom. Also, in a tetrahedron, 2 opposite bonds have the same axis $\gamma$, and the 3 pairs of opposite bonds have the 3 axes.

There are several values for the couplings, as follows, in kelvins, together with the Weiss temperature $\theta$ that they give, which is $3J+A$, as we will see in a moment:

\begin{center}
\begin{tabular}{|l|c|c|c|}
\hline
&$J$&$A$&$3J+A$\\
\hline
Pairs in diluted crystals \cite{owe}&$11.5\pm1$&&\\
Computation of the electrons \cite{kps}&13&5&44\\
Resonance of the order \cite{bpw}&13.8&0.9&42.3\\
Neutrons \cite{wtr}&8.6&1.7&27.5\\
\hline
\end{tabular}
\end{center}

\smallskip

The measured values of $\theta$ are $42.6$ K in \cite{kps}, $33$ K in \cite{wtr}, and $32\pm4$ K in \cite{owe}. So, the couplings are not fully known, and we will look for results which do not depend much on them. There is also a coupling $J_2$ between second neighbors, which is much smaller, about 0.2 K in \cite{kps} and 0.55 K in \cite{hov}, and which is 0 unless we say otherwise. At high temperature everything can be computed, and we have:

\begin{proposition}
For spins $1/2$ at random places, with concentration $p$, we have at high temperature
$$\frac{T\chi}{C}=1-\frac{p(3J+A)}{T}+O(T^{-2})\quad,\quad c=\frac{3p}{8T^2}\left(2J^2+(J+A)^2\right)+O(T^{-3})$$
with $C$ being the Curie constant of free spins, and with $c$ being the heat capacity per spin.
\end{proposition}

\begin{proof}
For a field along $z$, the first correction to $T\chi/C$ is $-1/(4T)$ times the sum over the neighbors of the coupling between the components $z$. There are in average $12p$ neighbors, and with the coupling $J$ for all of them, and with $A$ for those in the plane, which are $4p$ in average, we obtain $12pJ+4pA$, which gives the first formula. As for the heat capacity, this is the average of $H^2$ divided by $T^2$, per spin. There are $6p$ bonds per spin, and for each of them the average of the square of the energy is $(J^2+J^2+(J+A)^2)/16$, which gives the second formula.
\end{proof}

Thus, by measuring $\theta$ and the heat capacity one can find in principle $J$ and $A\geq0$, because $3(2J^2+(J+A)^2)-(3J+A)^2=2A^2$, and with crystals having various $p$ one can check that these quantities are proportional to $p$. With a coupling $J_2$ between second neighbors, which are 6 for each atom, one must replace $3J+A$ by $3J+A+3J_2/2$, and add $9pJ_2^2/(16T^2)$ to $c$.

Let us discuss now the classical states. The collinear states known since \cite{and} are made of planes. In a plane $z=c$, neighbors are opposite, and then the sum of the 4 neighbors in the next plane is 0 for each spin, so the planes do not see each other. Thus we have 2 choices for each plane. When all the planes are related by the translations of the cube, we have the type I, and when the signs are $++--$, with period 4, we have the type III, which is the one found in K$_2$IrCl$_6$ by Hutchings and Windsor \cite{hwi}. Here is the general result:

\begin{theorem}
For classical spins of length $S$, with $J>0$ and $A\geq0$, the minimal energy is $-2(J+A)S^2$ per atom. When $A>0$, the states having this energy in each tetrahedron are
$$S_{xyz}=S\left(\alpha(-1)^ya_x,\,\beta(-1)^zb_y,\,\gamma(-1)^xc_z\right)$$
with $\alpha^2+\beta^2+\gamma^2=1$, and with $a_x,b_y,c_z\in\{\pm1\}$. When $A=0$, they are those having sum $0$ on each tetrahedron.
\end{theorem}

\begin{proof}
Each bond belongs to 2 tetrahedra, so the energy is half of the sum of the energies of the tetrahedra. Consider a tetrahedron with spins $S_1,S_2,S_3,S_4$, and for an axis $\gamma$ denote by $(12),(34)$ the opposite bonds having this axis. The part of the energy containing $A$ and this axis is
$$A(S_1^\gamma S_2^\gamma+S_3^\gamma S_4^\gamma)=\frac{A}{2}\left((S_1^\gamma+S_2^\gamma)^2+(S_3^\gamma+S_4^\gamma)^2\right)-\frac{A}{2}\sum_i(S_i^\gamma)^2$$
and by summing over the 3 axes, and adding the part with $J$, the energy of the tetrahedron is
$$\frac{J}{2}\left(\Big|\sum_iS_i\Big|^2-4S^2\right)+\frac{A}{2}\sum_{\gamma,\,pairs}(S_i^\gamma+S_j^\gamma)^2-2AS^2$$
This is at least $-2(J+A)S^2$, and since there are 2 tetrahedra for each atom, we obtain the same bound for the energy per atom, which is reached by the collinear states. When $A=0$ we have equality when the sum of the spins is 0. When $A>0$ we have equality when $S_i^\gamma=-S_j^\gamma$ for each bond, with $\gamma$ being its axis, and in this case the sum is automatically 0.

Thus, for $A>0$, the component $z$ changes its sign along each bond $(\pm1,\pm1,0)$, and so it is of the form $(-1)^xh_z$, with $h_z$ depending only on $z$. Similarly the component $x$ is of the form $(-1)^yf_x$, and the component $y$ is of the form $(-1)^zg_y$. It remains to use the length, namely
$$f_x^2+g_y^2+h_z^2=S^2$$
for any $x,y,z$ with $x+y+z$ even. By replacing $x$ with $x+2$ we see that $f_x^2$ depends only on the parity of $x$, and the same holds for $g_y^2$ and $h_z^2$. We denote by $f_0,f_1$ and so on the corresponding values of the squares. We have then 4 equations:
$$f_0+g_0+h_0=f_1+g_1+h_0=f_1+g_0+h_1=f_0+g_1+h_1=S^2$$
With $u=f_0-f_1$ the first 3 equations give $g_1-g_0=u$ and $h_1-h_0=u$, and the first and the last one give $(g_1-g_0)+(h_1-h_0)=0$, and so $u=0$. Thus the squares are constant, and we obtain the formula in the statement. Conversely, these states satisfy all the conditions.
\end{proof}

For $A=0$ the above states are still there, and we can also rotate all the spins. But there are other states as well, for instance those where each plane $z=c$ has its own direction. Here is the complete list:

\begin{theorem}
The states of spins of length $1$ having sum $0$ on each tetrahedron are, up to a rotation of the spins, and up to permuting the axes $x,y,z$ of the crystal:
\begin{enumerate}
\item $S_{xyz}=(-1)^xu_z$, with $u_z$ being arbitrary unit vectors.

\item $S_{xyz}=(\alpha(-1)^xu_z,\,\beta(-1)^yb_x)$, with $u_z$ being unit vectors in the plane, $b_x\in\{\pm1\}$, and $\alpha^2+\beta^2=1$.

\item The states given by the formula in Theorem $1.2$.
\end{enumerate}
\end{theorem}

\begin{proof}
Two tetrahedra having in common the bond between $P$ and $P+(1,1,0)$ have as other vertices $P+(1,0,\pm1)$ and $P+(0,1,\pm1)$. So, with $h(Q)=S(Q+(0,0,2))-S(Q)$ we have $h(Q)+h(Q+(-1,1,0))=0$, and the same holds for the other bonds in the plane. Thus $h(Q)=(-1)^xk(z)$, and by choosing $a$ with $a(z+2)-a(z)=k(z)$, and by subtracting $(-1)^xa(z)$, which has sum 0 on each tetrahedron, we obtain a function having period 2 in the direction $z$. We do the same in the directions $x,y$, and we are left with a function having period 2 in all directions. This function has 4 values, with sum 0, so it is a combination of $(-1)^x,(-1)^y,(-1)^z$. We conclude that, with $a,b,c$ being vector valued,
$$S_{xyz}=(-1)^xa(z)+(-1)^yb(x)+(-1)^zc(y)$$

We use now the length. When the parities of $x,y,z$ are fixed, the signs are fixed, and by changing independently $x$ and $z$ we obtain that the differences $b(x+2)-b(x)$ are orthogonal to the differences $a(z+2)-a(z)$. So these differences, for $a,b,c$, span pairwise orthogonal spaces $U,V,W$. The components of $b,c$ in $U$ have period 2, so the component of $S$ in $U$ is $(-1)^xa_U(z)+(-1)^yb+(-1)^zc$, with $b,c\in U$ being constant, and since $(-1)^y=(-1)^x(-1)^z$ we can assume $b=0$. By changing $z$ into $z+2$, for both parities of $y$, we see that $|a_U(z)|$ has period 2, and that $c$ is orthogonal to $U$, so $c=0$. We do the same for $V,W$, and so the components in $U,V,W$ are
$$(-1)^xa_U(z)\quad,\quad(-1)^yb_V(x)\quad,\quad(-1)^zc_W(y)$$
and the component in the remaining directions is $(-1)^xa+(-1)^yb+(-1)^zc$, with $a,b,c$ being constant. With $f_z=|a_U(z)|^2+2(-1)^zab$, $g_x=|b_V(x)|^2+2(-1)^xbc$, $h_y=|c_W(y)|^2+2(-1)^yac$, the condition on the length is that $f_z+g_x+h_y$ is constant, and as in the previous proof, $f,g,h$ must be constant.

If $U,V,W$ are all 0, or all nonzero, we obtain the states in (3). If only $U$ is nonzero, then $c$ is orthogonal to $a,b$, and $S$ is the sum of $(-1)^x(a_U(z)+a+(-1)^zb)$, having constant length, and of $(-1)^zc$, which is a state as in (1) or (2). If $U,V$ are nonzero and $W=0$, then $ac=0$, and there is at most one remaining direction, so $a=0$ or $c=0$. We can include the remaining component into the first part when $c=0$, and into the second part when $a=0$, and we obtain the states in (2).
\end{proof}

The program {\tt classify.py} checks this on boxes, and finds the states in (2) most of the time, when starting with random spins. We call them mixtures, and we will use them too.

For $A=0$ many of these states are described by Balla, Iqbal and Penc in \cite{bip}. Regarding the states given by the formula in Theorem 1.2, in a box with $L$ planes in each direction the number of parameters is $3L$ signs and a point on a sphere, so we have many states, but the entropy per atom is 0. Among them, those of type III are selected by $J_2>0$, and those of type I by $J_2<0$. But even then $(\alpha,\beta,\gamma)$ remains arbitrary, as found in \cite{iba}, \cite{wtr}, and this is the object that we will look at. This freedom does not come from a symmetry when $A>0$, and so it can be removed by any small effect, such as the quantum fluctuations, or the empty places.

\section{Cutting the energy into pieces}

We discuss now spins $1/2$, with $A=0$ for simplifying. The classical energy is then $-J/2$ per atom, and the real one is lower. When looking at 4 spins, the energy is $J/2$ times $S(S+1)-3$, with $S$ being the total spin, and we obtain:

\begin{proposition}
For spins $1/2$ with $J>0$, $A=0$, at random places, with concentration $p$, the energy $E$ per place satisfies
$$E\geq-\frac{3J}{2}\,p^2(3-4p+2p^2)$$
with an error which is $O(p^3)$, when $p\to0$.
\end{proposition}

\begin{proof}
As before, $H$ is half of the sum of the energies of the tetrahedra, and there are 2 tetrahedra for each place. In a tetrahedron with 2, 3, 4 spins the minimal energies are $-3J/4$, $-3J/4$, $-3J/2$, so we obtain
$$E\geq-J\left(6p^2(1-p)^2\cdot\frac34+4p^3(1-p)\cdot\frac34+p^4\cdot\frac32\right)$$
which is the formula in the statement. When $p\to0$ the energy comes from the pairs of neighbors, whose number is $6p^2$ per place, each of them having energy $-3J/4$. This gives $-9Jp^2/2$, which is also the main term of the bound.
\end{proof}

One can go further, by looking at the clusters with 2 and 3 spins. There are 6 pairs, 8 triangles, and 42 other triples for each place, with energies $-3J/4$, $-3J/4$ and $-J$, and by taking into account the 18 neighbors of a pair we obtain $E/J=-9p^2/2+33p^3+O(p^4)$.

For the full crystal we obtain $E\geq-1.5J$, which is far from the classical value $-0.5J$. This method goes back to Anderson \cite{an2}, and can be improved by using bigger pieces. The octahedra give again $-1.5J$. The next natural piece is the cube of the crystal, with its 8 corners, and with the 6 centers of its faces:

\begin{theorem}
For spins $1/2$ on the full crystal, with $J>0$ and $A=0$, the energy per atom satisfies
$$-0.9216\,J\leq E\leq-\frac{13}{24}\,J$$
with the lower bound being given by a system of $14$ spins, with $24$ bonds of weight $a$, and $12$ bonds of weight $b$, subject to $4a+2b=1$.
\end{theorem}

\begin{proof}
For the lower bound consider the 14 atoms of a cube. There are 24 bonds between a corner and the center of a face, and 12 bonds between the centers of 2 faces which have a common edge. Let us take all the translations of this cube by vectors of the crystal, so that there is one cube for each atom. By counting, each bond belongs to several cubes, and by taking the average over the symmetries, the sum of the energies with weights $a,b$ is the energy of the crystal when $24a+12b=6$, which is the condition in the statement. Thus $E$ is at least the minimal energy of the 14 spins. We take $a=0.1254$ and $b=0.2492$. Each level appears in the sector $S^z=0$, of dimension 3432, and the program {\tt bound.py} checks that in this sector the matrix $H+(0.9216-10^{-6})J$ is positive, by finding its Cholesky decomposition. The rounding errors are of order $10^{-9}$, so this is a proof of the bound.

For the upper bound we start with a collinear state of type I, where each spin has 8 opposite neighbors and 4 parallel ones, and we choose a perfect matching of the atoms, made of opposite neighbors. On each pair we take the state $\cos t\,|\!\uparrow\downarrow\rangle-\sin t\,|\!\downarrow\uparrow\rangle$. With $x=\sin 2t$, each pair has energy $-J/4-Jx/2$, and the average of each spin is $\pm\sqrt{1-x^2}/2$. There are 7 other opposite neighbors, so the energy per atom is
$$E=J\left(-\frac18-\frac x4-\frac38(1-x^2)\right)$$
which at $x=1/3$ is $-13J/24$.
\end{proof}

The smallest eigenvalue of the 14 spins is $-0.92156\,J$, so with this method one cannot do much better. In comparison, the theory of spin waves gives $E\simeq-0.745J$, for the state of type III, which is in the middle of this interval.

\section{Clusters with few spins}

We discuss here the clusters. In a cluster having an odd number of spins $1/2$, each level has an even degeneracy, by the theorem of Kramers, when the couplings do not change by reversing all the spins. So, such a cluster has always an entropy of at least $\ln2$, and we have:

\begin{theorem}
For spins $1/2$ at random places, with concentration $p$, and with any couplings between neighbors which are invariant under reversing all the spins, the entropy per spin satisfies
$$S(p,T)\geq\kappa(p)\ln2\quad,\quad\kappa(p)=\left<\frac{\delta_{n\ odd}}{n}\right>$$
at any $T\geq0$, with $n$ being the size of the cluster of a random spin. If the couplings are of the form $J_{ij}S_iS_j$, then $T\chi$ is at least $\kappa(p)$ times the Curie constant of free spins, at any $T>0$. Moreover, we have $\kappa(p)\geq(1-p)^{12}$, and so these quantities are nonzero for any $p<1$.
\end{theorem}

\begin{proof}
The entropy is the sum of the entropies of the clusters, all of them being positive. The entropy of a finite cluster increases with the temperature, and its limit at $T=0$ is the logarithm of the degeneracy of its ground state, and this is what we mean by entropy at $T=0$. When $n$ is odd this degeneracy is at least 2, and by counting each cluster with weight $1/n$ for each of its spins, we obtain the first bound. Regarding the second one, when the couplings are as in the statement the total spin $s$ of each level is well defined, and $T\chi$ is the average of $s(s+1)/3$ over the levels, in units where a free spin gives $1/4$. When $n$ is odd we have $s\geq1/2$ for all the levels, and we obtain the bound. Finally, the isolated spins, having 12 empty places around, give the last bound.
\end{proof}

The number $\kappa(p)$ can be expanded in powers of $p$, by counting the clusters with 1, 3, 5 spins, together with their numbers of empty neighbors. With $q=1-p$ we have
$$\kappa=q^{12}+p^2(8q^{22}+12q^{23}+30q^{24})+p^4\kappa_5+p^6\kappa_7+\ldots$$
with $\kappa_5=24q^{28}+6q^{29}+132q^{30}+264q^{31}+423q^{32}+780q^{33}+1194q^{34}+1212q^{35}+846q^{36}$, and with the 8 clusters of the first type being the triangles. These numbers were found by Lorenz, May and Ziff \cite{lmz}, and we refer to \cite{hch}, \cite{shb} for more on such clusters. We have equality in both the bounds of Theorem 3.1, for the finite clusters and at $T=0$, when the odd clusters have a ground state which is a single spin $1/2$, and when the even ones have a single ground state of spin 0. This is what happens most of the time, with the first exceptions being the triangles, which have 2 such states, the full tetrahedra, which have 2 states of spin 0, and 44 of the 475 clusters with 4 spins, where the spin is 1. Here is the situation up to 6 spins:

\begin{center}
\begin{tabular}{|l|c|c|c|c|c|c|}
\hline
Number of spins&1&2&3&4&5&6\\
\hline
Clusters, per place&1&6&50&475&4881&52835\\
\hline
With one ground state of minimal spin&1&6&42&429&4770&44013\\
\hline
\end{tabular}
\end{center}

\smallskip

This is computed by the program {\tt animals.py}. Here are some values of $\kappa$, found by growing at least 100000 random clusters with {\tt odd.c}, the last digit being uncertain. We include for comparison the entropy left in the ferromagnet, divided by $\ln2$, which is the average of $\log_2(n+1)/n$, as found in \cite{cba}:

\begin{center}
\begin{tabular}{|l|c|c|c|c|c|c|}
\hline
$p$&0.05&1/11&0.1&0.15&0.2&0.25\\
\hline
$\kappa(p)$&0.584&0.385&0.350&0.196&0.093&0.038\\
\hline
Ferromagnet&0.862&0.725&0.691&0.481&0.226&0.071\\
\hline
\end{tabular}
\end{center}

\smallskip

The true entropy is a bit bigger, because of the exceptions. The first one is exact, as follows:

\begin{proposition}
With the couplings $J>0$, $A\geq0$, an isolated triangle has a ground state of degeneracy $4$, and so, at any temperature,
$$\frac{S(p,T)}{\ln2}\geq\kappa(p)+8p^2q^{22}$$
which is at least $0.391$ for $p=1/11$, and at least $0.09$ for $0.199\leq p\leq0.1995$.
\end{proposition}

\begin{proof}
The energy levels of a triangle were found by Wilson, Zhu and Haraldsen \cite{wzh}, and here is a short proof. The 3 bonds have the 3 different axes. We have $4H=\sum_{(ij),a}c_{ij}^a\sigma_i^a\sigma_j^a$, with $\sigma$ being the Pauli matrices, and with $c_{ij}^a$ being $J$ or $J+A$. When computing $(4H)^2$, the squares of the terms give $6J^2+3(J+A)^2$. The products of 2 terms with different bonds and different $a$ anticommute, and cancel. For a given bond $(ij)$ and $a$, the products $\sigma_i^a\sigma_k^a\cdot\sigma_k^a\sigma_j^a$ give twice $c_{ik}^ac_{kj}^a\sigma_i^a\sigma_j^a$, and the products on the bond itself give $-2c_{ij}^bc_{ij}^c\sigma_i^a\sigma_j^a$, with $b,c$ being the other 2 axes. These numbers $c_{ik}^ac_{kj}^a$ and $c_{ij}^bc_{ij}^c$ are equal, both being $J^2$ when $a$ is the axis of $(ij)$, and $J(J+A)$ otherwise. We conclude that
$$(4H)^2=9J^2+6JA+3A^2$$
and since $Tr(H)=0$, there are 2 levels, each of them with degeneracy 4. So each triangle has one more bit of entropy, compared to the theorem of Kramers, and there are $8$ triangles for each place, with 22 neighbors, which gives the formula. The numerical values come from the program {\tt count.c}, which counts the 80757819 clusters with 9 spins, and the smaller ones, and keeps the terms with $n\leq9$ in $\kappa$, the last assertion being obtained by evaluating the powers of $p$ and $q$ at the worst endpoint.
\end{proof}

The case $p=1/11$ is important, because the crystals with about 1 iridium for 10 platinum exist, and were used in \cite{hov}. Here 96\% of the spins are in clusters with at most 11 spins, and for these clusters we can find all the energy levels. The program {\tt curves.py} gives:

\begin{center}
\begin{tikzpicture}
\draw[->] (0,0)--(11.3,0) node[right] {\small $T/J$};\draw[->] (0,0)--(0,4.3);
\draw (0.000,0)--(0.000,-.08) node[below] {\footnotesize 0.02};\draw (1.974,0)--(1.974,-.08) node[below] {\footnotesize 0.05};\draw (3.467,0)--(3.467,-.08) node[below] {\footnotesize 0.1};\draw (4.960,0)--(4.960,-.08) node[below] {\footnotesize 0.2};\draw (6.934,0)--(6.934,-.08) node[below] {\footnotesize 0.5};\draw (8.427,0)--(8.427,-.08) node[below] {\footnotesize 1};\draw (9.920,0)--(9.920,-.08) node[below] {\footnotesize 2};\draw (0,0.00)--(-.08,0.00) node[left] {\footnotesize 0};\draw (0,2.00)--(-.08,2.00) node[left] {\footnotesize 0.5};\draw (0,4.00)--(-.08,4.00) node[left] {\footnotesize 1};
\draw[brown,dashed] (0,1.541)--(10.8,1.541) node[right] {\small $\kappa$};
\draw[magenta,very thick] plot[smooth] coordinates {(0.000,1.581) (1.974,1.582) (3.467,1.592) (4.340,1.622) (4.960,1.678) (5.833,1.858) (6.453,2.072) (6.934,2.274) (7.659,2.597) (8.427,2.912) (9.300,3.199) (9.920,3.355) (10.793,3.517)};
\draw[blue,thick] plot[smooth] coordinates {(0.000,1.600) (1.974,1.610) (3.467,1.649) (4.340,1.740) (4.960,1.893) (5.833,2.295) (6.453,2.673) (6.934,2.962) (7.659,3.321) (8.427,3.570) (9.300,3.722) (9.920,3.778) (10.793,3.818)};
\end{tikzpicture}

\smallskip

{\footnotesize $T\chi$ divided by the Curie constant (magenta) and the entropy divided by $\ln2$ (blue), for $p=1/11$.}
\end{center}

In this picture the spins in bigger clusters, which are 3.8\% of the total, were not counted. At $T=0$ we obtain 0.395 for the susceptibility, and 0.400 for the entropy, compared to $\kappa=0.385$. Most of the change takes place between $T=0.15J$ and $T=J$, and below $0.1J$ both the quantities are almost constant.

This computation uses only $J$, and there are 2 other couplings, namely $A$, and the coupling $J_2$ between second neighbors. With $A$ the total spin is no longer conserved, and with $J_2$ there are more bonds, each place having 6 second neighbors. The program {\tt salts.py} starts with a random spin, adds the spins connected to it by the couplings $J$, and then those connected by the couplings $J_2$, as long as there are at most 8 spins, and then diagonalizes everything. Here is the result for $T\chi$, divided by the Curie constant, for the same 5000 random crystals, with $p=1/11$:

\begin{center}
\begin{tabular}{|l|c|c|c|c|c|c|c|}
\hline
$T/J$&0.02&0.05&0.1&0.15&0.2&0.5&1\\
\hline
$A=0$, $J_2=0$&0.395&0.395&0.397&0.404&0.417&0.556&0.704\\
\hline
$A=0.2J$, $J_2=0$&0.395&0.395&0.397&0.402&0.413&0.542&0.692\\
\hline
$A=0.2J$, $J_2=0.02J$&0.364&0.384&0.391&0.399&0.411&0.541&0.691\\
\hline
$A=0.2J$, $J_2=0.05J$&0.323&0.365&0.382&0.393&0.406&0.538&0.689\\
\hline
\end{tabular}
\end{center}

\smallskip

The statistical error is 0.007, but the differences between the lines are more precise, because the crystals are the same. We can see that $A$ has almost no effect, and that $J_2$ matters only at low temperature. We can formulate a prediction, for the values $J\simeq11$ K, and $J_2/J$ between 0.02 and 0.05, which are those found in the experiments:

\begin{proposition}
In the crystals having $1$ iridium for $10$ platinum, the susceptibility between $0.05J$ and $0.15J$, so between about $0.5$ K and $1.6$ K, is close to that of free spins, with the Curie constant multiplied by a number between $0.36$ and $0.40$.
\end{proposition}

\begin{proof}
This is a numerical result, coming from the above table. The spins in bigger clusters, which are 8\% of the total here, were not counted, and for 27\% of the spins some of the bonds $J_2$ were cut, because of the limit of 8 spins. With a limit of 10 spins these numbers become 5\% and 24\%, and the values at $0.05J$ and $0.15J$ change by less than $0.003$.
\end{proof}

At lower temperatures the curve goes down, and this depends on $J_2$, which can be found in this way. We recall that there are 2 values for $J_2$, namely 0.2 K in \cite{kps}, by computing the electrons, and 0.55 K in \cite{hov}, from groups of 3 spins. In our table these correspond to the last 2 lines, and at $0.2$ K the susceptibilities differ by 12\%.

\section{Entropy of the infinite cluster}

For a ferromagnet the infinite cluster has no entropy at $T=0$ \cite{cba}. For an antiferromagnet with $A=0$, we will see that there is some entropy, coming from certain places at the border of the cluster. The basic object is a tetrahedron, having one vertex in common with the rest of the cluster:

\begin{theorem}
Consider spins $1/2$ with couplings $JS_iS_j$ on a finite graph, with $J>0$, and assume that there are $m$ disjoint triples of spins, such that the $3$ spins of a triple are neighbors of each other, and have only one more neighbor, which is the same for all $3$. Then the degeneracy of the ground state is at least $2^m$.
\end{theorem}

\begin{proof}
Consider one triple, denote by $r$ the common neighbor, and by $L$ the sum of the 3 spins of the triple. With $H_0$ being the energy of the rest, including $r$, we have
$$H=H_0+J\left(\frac{L^2}{2}-\frac98+S_rL\right)$$
The space of the 3 spins is the sum of a space with spin $3/2$, and of 2 copies of the spin $1/2$. Here $H$ depends on the triple only via $L$, so it commutes with $L^2$, and acts in the same way on the 2 copies of the spin $1/2$. Thus, all the levels with $L$ having spin $1/2$ have an even degeneracy, and we must prove that the ground state is of this type, no matter what the rest is.

Let $E_0$ be the minimum of $H_0$. When $L$ has spin $3/2$ the first term is $3J/4$, and $JS_rL$ is at least $-5J/4$, so the energy is at least $E_0-J/2$. When $L$ has spin $1/2$ the first term is $-3J/4$, and by taking a ground state of $H_0$, and the average of the states of a spin $1/2$ for $L$, the average of $S_rL$ is 0. Thus the minimum is at most $E_0-3J/4$, which is smaller than $E_0-J/2$.

With $m$ triples, this argument applies to each of them, with the other ones being included in the rest, so in the ground states all the sums $L_1,\ldots,L_m$ have spin $1/2$. The space of states of this type is a tensor product with $(\mathbb C^2)^{\otimes m}$, on which $H$ acts trivially, and this gives the result.
\end{proof}

This is similar to what happens in the chains of tetrahedra studied by Mambrini, Tr\'ebosc and Mila \cite{mtm}, with the difference that here the rest is arbitrary. Since in a random crystal any finite configuration appears with a positive density, we obtain:

\begin{theorem}
For spins $1/2$ on the face-centered cubic crystal, with $J>0$ and $A=0$, at random places with $p_c<p<1$, the infinite cluster has a positive entropy at $T=0$. More precisely, if $\rho$ is the density of the triples in Theorem $4.1$ which are attached to the infinite cluster, then
$$S(p,T)\geq S_{fin}(p)+\frac{\rho}{p}\ln2$$
at any temperature, with $S_{fin}(p)$ being the entropy at $T=0$ of the finite clusters, per spin, and we have $\rho>0$.
\end{theorem}

\begin{proof}
In a big box, the entropy is at least the logarithm of the degeneracy of the ground state, and so the inequality follows from Theorem 4.1, applied to the intersection of the infinite cluster with the box, and to the triples which are not close to the border, by letting the box become infinite. The triples are disjoint, because each of their spins has exactly 3 neighbors, which are the other 2 spins and the vertex $r$, and $r$ has at least 4 neighbors.

It remains to prove that $\rho>0$. Consider the vertex $0$, the triple $(1,1,0),(1,0,1),(0,1,1)$, and the 21 other neighbors of this triple. Let $G$ be the crystal without these 24 points. The points $(-k,-k,0)$ with $k\geq1$ belong to $G$, so $0$ is in the infinite component of $G$. Since $p>p_c$, and since we have removed finitely many points, there is still an infinite cluster in $G$, so a certain point $i$ of this component is in an infinite cluster with positive probability. By asking for spins on a path from $0$ to $i$, we conclude that $0$ is in an infinite cluster of $G$ with a probability $\theta>0$. This does not depend on what happens at the 24 points, where we need 3 spins and 21 empty places, and so we have $\rho\geq p^3q^{21}\theta>0$.
\end{proof}

The number of these triples can be computed by simulation. The program {\tt pendant.c} finds the following values, for 4 crystals with $128^3$ places:

\begin{center}
\begin{tabular}{|l|c|c|c|c|c|}
\hline
$p$&0.205&0.22&0.25&0.3&0.4\\
\hline
Spins in the infinite cluster&46\%&72\%&89\%&97\%&99.7\%\\
\hline
$\rho/p$, times $10^4$&1.0&1.3&1.3&0.7&0.1\\
\hline
\end{tabular}
\end{center}

\smallskip

So the effect is small, but the important point is that the entropy is not zero. There are also other pieces attached by one vertex, having the same property. The program {\tt pieces.py} looks at all the connected pieces with at most 5 spins, attached to a vertex $r$. With $A=0$, for 19 of them, up to symmetry, the ground state has a double degeneracy for all the surroundings that we tested, the first one being the above triple. With $A=0.2J$ there is no such piece. So, when $A>0$ the question remains open, and we will come back to this at the end.

\section{Around one empty place}

We discuss now the crystals having few empty places. Let us begin with classical spins, and with one empty place, in the states from section 1. If we remove a spin $S_0$, without changing the other ones, the energy increases by $4(J+A)S^2$, which is the same for all these states. Then, the neighbors feel a new force. The field on a neighbor $i$ was parallel to $S_i$, and now there is an extra field $(J+AP_\gamma)S_0$, with $P_\gamma$ being the projection on the axis of the bond. When all the spins are along an axis of the cube, or along any axis when $A=0$, this extra field is parallel to $S_i$ too, and there is no force. But in the other cases the spins turn, and some energy is gained.

Let us look at the simplest case, with $A=0$. We use the planes $z=c$. In each plane neighbors are opposite, and we assume that the directions in the planes are alternately $u$ and $v$, which are unit vectors with $u\perp v$. When removing a spin $S_0=\pm Su$, in the planes in direction $v$ around it there are 4 neighbors, forming a square, and here is what happens:

\begin{theorem}
For classical spins with $J>0$ and $A=0$, in the above state, consider the modifications where only the spins in the $2$ planes next to the empty place move, by turning in the plane spanned by $u,v$. The energy gained in this way is, in the harmonic approximation,
$$\Delta=\left(2-\frac{4}{\pi}\right)JS^2\simeq0.727\,JS^2$$
with the closest spins turning by $1/2-1/\pi$ radians, or $10.4$ degrees, towards the direction of the missing spin. Without any approximation, the gain is at least $0.718\,JS^2$.
\end{theorem}

\begin{proof}
In the plane next to the empty place, with direction $v$, we write the spins as follows, with $\sigma_i=\pm1$ being the signs for the initial state:
$$S_i=S\sigma_i(\cos\varphi_i\,v+\sin\varphi_i\,u)$$
The energy of the bonds in the plane is $-JS^2\sum\cos(\varphi_i-\varphi_j)$. For the bonds with the planes around, which have direction $u$, and which we do not move, we have $\sigma_i\sigma_kJS^2\sin\varphi_i$, and for each $i$ the sum over the 4 neighbors $k$ in one plane is 0, except when one of them is missing. Thus, with $0$ being the empty place, the change of the energy is
$$JS^2\left(\sum_{(ij)}(1-\cos(\varphi_i-\varphi_j))-\sum_i\sigma_i\sigma_0\sin\varphi_i\right)$$
with the second sum being over the 4 neighbors of the empty place in the plane. These form a square, and the numbers $f_i=\sigma_i\sigma_0$ are alternating on this square. In the harmonic approximation we have to minimize $\frac12\sum(\varphi_i-\varphi_j)^2-\sum f_i\varphi_i$, and the solution is $\varphi=Gf$, with $G$ being the Green function of the square crystal, and the gain is $\frac12\sum f_i\varphi_i$. We have $G(0)-G(r)=1/4$ for the neighbors, and $1/\pi$ for the points on the diagonal \cite{spi}, and so
$$\sum_if_i\varphi_i=4\left(G(0)-2G(1,0)+G(1,1)\right)=4\left(\frac{2}{4}-\frac{1}{\pi}\right)=2-\frac{4}{\pi}$$
Thus for the 4 spins we have $|\varphi_i|=1/2-1/\pi$, and since there are 2 planes around, each of them giving $1/2$ of the above number, we obtain the formula of $\Delta$.

For the last assertion, we use the same angles $\varphi$ in the exact formula. We have $1-\cos t\leq t^2/2$, and $\sin t\geq t-t^3/6$ for $t\geq0$, so with $c=2-4/\pi$ the gain is at least
$$JS^2\left(c-8\cdot\frac{(c/4)^3}{6}\right)\simeq0.7188\,JS^2$$
The angles decrease like the inverse of the square of the distance, so by cutting them far from the empty place we obtain finite modifications, whose gain is as close as we want to this number.
\end{proof}

Here is how this looks in the plane next to the empty place, the angles being computed by the program {\tt angles.py}:

\begin{center}
\begin{tikzpicture}[scale=.95]
\draw[->,magenta,thick] (-3.008,-1.320)--(-2.992,-0.680);\draw[->,blue,thick] (-2.995,0.320)--(-3.005,-0.320);\draw[->,magenta,thick] (-2.995,0.680)--(-3.005,1.320);\draw[->,blue,thick] (-3.008,2.320)--(-2.992,1.680);
\draw[->,blue,thick] (-1.985,-0.680)--(-2.015,-1.320);\draw[->,magenta,thick] (-2.013,-0.320)--(-1.987,0.320);\draw[->,blue,thick] (-2.013,1.320)--(-1.987,0.680);\draw[->,magenta,thick] (-1.985,1.680)--(-2.015,2.320);
\draw[->,magenta,thick] (-1.029,-1.319)--(-0.971,-0.681);\draw[->,blue,thick] (-0.957,0.317)--(-1.043,-0.317);\draw[->,magenta,thick] (-0.957,0.683)--(-1.043,1.317);\draw[->,blue,thick] (-1.029,2.319)--(-0.971,1.681);
\draw[->,blue,thick] (0.043,-0.683)--(-0.043,-1.317);\draw[->,magenta,thick] (-0.166,-0.274)--(0.166,0.274);\draw[->,blue,thick] (-0.166,1.274)--(0.166,0.726);\draw[->,magenta,thick] (0.043,1.683)--(-0.043,2.317);
\draw[->,magenta,thick] (1.043,-1.317)--(0.957,-0.683);\draw[->,blue,thick] (0.834,0.274)--(1.166,-0.274);\draw[->,magenta,thick] (0.834,0.726)--(1.166,1.274);\draw[->,blue,thick] (1.043,2.317)--(0.957,1.683);
\draw[->,blue,thick] (1.971,-0.681)--(2.029,-1.319);\draw[->,magenta,thick] (2.043,-0.317)--(1.957,0.317);\draw[->,blue,thick] (2.043,1.317)--(1.957,0.683);\draw[->,magenta,thick] (1.971,1.681)--(2.029,2.319);
\draw[->,magenta,thick] (3.015,-1.320)--(2.985,-0.680);\draw[->,blue,thick] (2.987,0.320)--(3.013,-0.320);\draw[->,magenta,thick] (2.987,0.680)--(3.013,1.320);\draw[->,blue,thick] (3.015,2.320)--(2.985,1.680);
\draw[->,blue,thick] (3.992,-0.680)--(4.008,-1.320);\draw[->,magenta,thick] (4.005,-0.320)--(3.995,0.320);\draw[->,blue,thick] (4.005,1.320)--(3.995,0.680);\draw[->,magenta,thick] (3.992,1.680)--(4.008,2.320);
\draw[->,brown!60] (-2.67,-0.50)--(-2.33,-0.50);\draw[->,brown!60] (-2.33,0.50)--(-2.67,0.50);\draw[->,brown!60] (-2.67,1.50)--(-2.33,1.50);\draw[->,brown!60] (-1.33,-0.50)--(-1.67,-0.50);\draw[->,brown!60] (-1.67,0.50)--(-1.33,0.50);\draw[->,brown!60] (-1.33,1.50)--(-1.67,1.50);\draw[->,brown!60] (-0.67,-0.50)--(-0.33,-0.50);\draw[->,brown!60] (-0.33,0.50)--(-0.67,0.50);\draw[->,brown!60] (-0.67,1.50)--(-0.33,1.50);\draw[->,brown!60] (0.67,-0.50)--(0.33,-0.50);\draw[brown,thick] (.5,.5) circle (.13);\draw[->,brown!60] (0.67,1.50)--(0.33,1.50);\draw[->,brown!60] (1.33,-0.50)--(1.67,-0.50);\draw[->,brown!60] (1.67,0.50)--(1.33,0.50);\draw[->,brown!60] (1.33,1.50)--(1.67,1.50);\draw[->,brown!60] (2.67,-0.50)--(2.33,-0.50);\draw[->,brown!60] (2.33,0.50)--(2.67,0.50);\draw[->,brown!60] (2.67,1.50)--(2.33,1.50);\draw[->,brown!60] (3.33,-0.50)--(3.67,-0.50);\draw[->,brown!60] (3.67,0.50)--(3.33,0.50);\draw[->,brown!60] (3.33,1.50)--(3.67,1.50);
\end{tikzpicture}

\smallskip

{\footnotesize An empty place (circle) in a plane with horizontal spins (brown), and the tilts of the vertical spins in the next plane (magenta and blue). The angles are multiplied by 3 in the picture, the biggest ones being $10.4^\circ$.}
\end{center}

When $A>0$ the above states have no longer the minimal energy, in general, and we must use those in Theorem 1.2. Here there is a simple way of moving the spins, which gives an explicit bound:

\begin{theorem}
For classical spins with $J>0$ and $A\geq0$, consider the state $S_{xyz}=S((-1)^z,0,(-1)^x)/\sqrt2$, with $2$ axes. By moving $8$ of the neighbors of an empty place we gain at least the energy
$$\Delta_A=8S^2\left(\sqrt{\Big(J+\frac A2\Big)^2+\Big(6J+\frac{7A}2\Big)^2}-6J-\frac{7A}2\right)$$
and this number is at least $0.66\,JS^2$, for any $A\geq0$.
\end{theorem}

\begin{proof}
We can assume $S=1$. Let $0$ be the empty place, and $S_0=(1,0,1)/\sqrt2$ the missing spin. The 4 neighbors in the plane $y=0$ are equal to $-S_0$, and we do not move them. The other 8 neighbors are $R=(1,0,-1)/\sqrt2$ for the points $(\pm1,\pm1,0)$, and $-R$ for the points $(0,\pm1,\pm1)$. We have $R\perp S_0$, and we turn all these 8 spins by the same angle $t$ towards $S_0$, so that the new spins are $\cos t\,S_i+\sin t\,S_0$.

Before removing the spin $S_0$, the field on a spin $S_i$ was $4(J+A)S_i$, because the energy per atom is $-2(J+A)$. By removing $S_0$ we add to it the field $(J+AP_\gamma)S_0$, with $\gamma=z$ for the first 4 spins, and $\gamma=x$ for the last 4 ones. In both cases, by computing the scalar products, this field is
$$(J+AP_\gamma)S_0=\Big(J+\frac A2\Big)S_0-\frac A2\,S_i$$
Thus the gain coming from the fields is $(J+A/2)\sin t-(4J+7A/2)(1-\cos t)$ for each of the 8 spins. It remains to add the interactions between these spins. Inside each of the 2 groups there are no neighbors, and between the 2 groups there are 8 bonds, all having the axis $\gamma=y$, so that only $J$ matters. For such a bond the change of the 2 spins is $\sin t\,S_0\mp(1-\cos t)R$, and the product of these 2 vectors is $\sin^2t-(1-\cos t)^2=2\cos t(1-\cos t)$. Since this is at most $2(1-\cos t)$, the total gain is at least
$$8\left(\Big(J+\frac A2\Big)\sin t-\Big(6J+\frac{7A}2\Big)(1-\cos t)\right)$$
and the maximum over $t$ is the number $\Delta_A$. Finally, with $J=1$ and $a=A/2$ we have $\Delta_A=8(\sqrt{(1+a)^2+(6+7a)^2}-6-7a)$. The derivative is positive when $(43+50a)^2>49(37+86a+50a^2)$, and the difference of these numbers is $36+86a+50a^2$, so $\Delta_A$ increases with $A$. At $A=0$ it is $8(\sqrt{37}-6)=0.6621$, and this finishes the proof.
\end{proof}

By using the 3 axes we can move all the 12 neighbors, and the computation is even simpler:

\begin{theorem}
For classical spins with $J>0$ and $A\geq0$, consider the state $S_{xyz}=S((-1)^y,(-1)^z,(-1)^x)/\sqrt3$, with $3$ axes. By moving the $12$ neighbors of an empty place we can gain the energy
$$S^2\left(\frac{24}{49}\,J+\frac{976}{2401}\,A\right)$$
which is at least $0.4(J+A)S^2$, for any $A\geq0$.
\end{theorem}

\begin{proof}
We can assume $S=1$, and that the empty place is $0$, with the missing spin being $S_0=(1,1,1)/\sqrt3$. At the points $(0,\pm1,\pm1)$ the spin is $n/\sqrt3$ with $n=(-1,-1,1)$, and we replace it by $(n+d)/\sqrt3$, with
$$d=\frac{1}{49}(12,-4,6)\quad,\quad n+d=\frac{1}{49}(-37,-53,55)$$
We do the same for the other neighbors, by permuting cyclically the coordinates of the points, and the components of the spins. Since $37^2+53^2+55^2=3\cdot49^2$, the new spins have length 1.

The derivative of the energy with respect to the above spin was $-4(J+A)n/\sqrt3$, and by removing $S_0$ we subtract from it the vector $(J+A,J,J)/\sqrt3$. We have $nd=-2/49$ and $(1,1,1)d=14/49$, so the change of the energy coming from these derivatives is, for each of the 12 spins,
$$\frac13\left(\frac{8(J+A)}{49}-\frac{14J+12A}{49}\right)=-\frac{6J+4A}{147}$$
It remains to add the interactions between the vectors $d$, for the 24 bonds between the 12 neighbors. These bonds are between points of different types, and with $d=(d_1,d_2,d_3)$ we have $d_1d_2+d_2d_3+d_3d_1=0$, so the part with $J$ vanishes. In the part with $A$, each bond contributes $Ad_2d_3/3=-8A/2401$. By summing, the gain is $(24J+16A)/49+192A/2401$, which is the number in the statement.
\end{proof}

When $A$ is not very big, we can do better by moving 24 more spins. This is again a computation with rational numbers, but longer:

\begin{theorem}
For classical spins with $J>0$ and $A\geq0$, consider the same state $S_{xyz}=S((-1)^y,(-1)^z,(-1)^x)/\sqrt3$. By moving $36$ spins around an empty place we can gain the energy
$$S^2\,\frac{83175392J+20152A}{98903025}$$
which is at least $0.84\,JS^2$, for any $A\geq0$.
\end{theorem}

\begin{proof}
We can assume $S=1$, and that the empty place is $0$. At the 4 points $(0,\pm1,\pm1)$ and at the 8 points $(\pm2,\pm1,\pm1)$ the spin is $(-1,-1,1)/\sqrt3$. We add to it $d/\sqrt3$ for the first points, and $r/\sqrt3$ for the last ones, with
$$d=\frac{1}{1105}(174,72,210)\quad,\quad r=-\frac{1}{765}(10,32,44)$$
and we do the same for the other axes, by permuting cyclically the coordinates of the points, and the components of the spins. The new spins have length 1, because $(-1,-1,1)+d$ and $(-1,-1,1)+r$ have square length 3. So, we have a modification of 36 spins. There are finitely many bonds containing them, and by summing their energies, which are rational numbers, we obtain the formula in the statement. This is done by the program {\tt exact.py}, with exact fractions, and this program checks the previous theorem too.
\end{proof}

This is not far from the best value for this state. By moving all the spins at distance at most $R$, in units where the neighbors are at distance $\sqrt2$, and by minimizing the energy numerically, we obtain the gain $0.92JS^2$ for $A=0$, and $0.90JS^2$ for $A=0.2J$, with $R=11$. These values do not change much with $R$, from $R=5$ to $R=11$, which means that here the relevant spins are close to the empty place. We will see now that for the collinear states the situation is completely different.

\section{Planes which turn freely}

In a collinear state along an axis of the cube there is no force around an empty place. But this does not mean that the state is stable. In fact, for any $A\geq0$, one can always gain energy, by turning a plane of spins on a big region:

\begin{theorem}
For classical spins with $J>0$ and $A\geq0$, consider a collinear state $S_{xyz}=S(0,0,(-1)^xc_z)$, with $c_z\in\{\pm1\}$ being arbitrary signs. Then by moving finitely many spins around an empty place, one can gain some energy.
\end{theorem}

\begin{proof}
We can assume $S=1$, and that the empty place is $0$. In the plane $x=1$ we turn the spins towards the axis $x$, by the small angles $t(-1)^zb_i$, with $b_i$ vanishing outside a finite region. In this plane the axis $\gamma$ of the bonds is $x$, and neighbors have opposite signs $(-1)^z$. In the full crystal the field on each spin has length $4(J+A)$, so by looking at the terms in $t^2$, the change of the energy is
$$\frac{t^2}{2}(J+A)\sum_{(ij)}(b_i-b_j)^2$$
with the sum being over the bonds in the plane. Without the spin $S_0$, the length of the field changes for its 4 neighbors in this plane. For the points $(1,\pm1,0)$ it changes by $-(J+A)$, and for the points $(1,0,\pm1)$ by $-Jc_0c_{\pm1}$. So, if $b_i=1$ at these 4 points, we must add
$$-\frac{t^2}{2}\left(2(J+A)+Jc_0(c_1+c_{-1})\right)$$
If $c_0(c_1+c_{-1})\geq0$, this is at most $-t^2(J+A)$. In the other case we use the plane $y=1$ instead of $x=1$, and the axis $y$, where the sign of the last term changes, and the conclusion is the same.

It remains to choose $b_i$ such that the first term is small. We use the squares $k=0,1,2,\ldots$ around the above 4 points, in the square crystal formed by the plane, and we take $b_i=1-H_k/H_n$ on the square number $k\leq n$, with $H_k=1+1/2+\ldots+1/k$. There are $8k$ bonds between the squares $k-1$ and $k$, so the sum is $\sum_k8k/(kH_n)^2=8/H_n$. Thus the change of the energy is at most $t^2(J+A)(4/H_n-1)$, which is negative for $n$ big enough, and for $t$ small.
\end{proof}

The point with this proof is that in dimension 2 one can go from 1 to 0 with a very small cost, by using a logarithm, and this is the same reason why there is no order for such spins in dimension 2 \cite{mwa}. In particular, when looking for minima of the energy by following the forces, one must add some noise at the beginning, in order not to stay at the collinear states, which are not minima.

When $A=0$ we can go much further, because in the first 2 cases of Theorem 1.3 the planes $z=c$ are completely free. We call states made of planes those in (1), and we recall that those in (2) are called mixtures.

\begin{theorem}
For classical spins with $J>0$ and $A=0$, the supremum of the energy gained by moving finitely many spins around an empty place is the same for all the states made of planes, and for all the mixtures. In particular, it is the same for the collinear states of type I and III.
\end{theorem}

\begin{proof}
We can assume $J=S=1$, and that the empty place is $0$. Consider first 2 mixtures $S,S'$ with vectors $u_z,u_z'$, and with the same $\beta$ and $b_x$, or 2 states made of planes, which we regard as mixtures with $\beta=0$, with $u_z,u_z'$ being vectors in space. Consider a modification of $S'$, which gains the energy $g$, and which moves only spins at distance at most $r$. We will modify $S$, as to gain at least $g-\varepsilon$.

For $R>r$ consider the function $\psi$ which is 1 at distance at most $r+2$ from the origin, which is 0 at distance at least $R$, and which is $\ln(R/d)/\ln(R/(r+2))$ at distance $d$ between them. For each of the planes $|z|\leq r+2$ we choose an arc $\gamma_z$ of unit vectors, with constant speed and of length at most $\pi$, going from $u_z$ to $u_z'$, and we replace $u_z$ at the place $i$ by $v_i=\gamma_z(\psi(i))$, without changing the last component. Inside the radius $r+2$ we have now the state $S'$, and we can use its modification, which gains $g$. It remains to compute the cost of the turning. The last component does not contribute, and for 2 neighbors in a plane we have $|v_i-v_j|\leq\pi|\psi(i)-\psi(j)|$, so for each plane
$$\sum_{(ij)}(1-v_iv_j)=\frac12\sum_{(ij)}|v_i-v_j|^2\leq\frac{K}{\ln(R/r)}$$
with $K$ depending only on $r$, since the sum of the numbers $1/d^2$ over the plane, between $r$ and $R$, is of order $\ln(R/r)$.

Regarding the bonds between 2 neighboring planes, the signs are $-1$ for the 2 neighbors $i+(\pm1,0,1)$, and $1$ for the 2 neighbors $i+(0,\pm1,1)$. With $d=(1,1,0)$ and $e=(1,-1,0)$, and with $i'=i+(-1,0,1)$, the corresponding energy is, up to the factor $\alpha^2$,
$$-\sum_iv_i\left(v_{i'}-v_{i'+d}-v_{i'+e}+v_{i'+d+e}\right)$$
The quantity between brackets is a difference in the direction $d$ of a difference in the direction $e$. Since the sums are finite, up to constant vectors which do not contribute, we can move one of the differences on $v_i$, and by Cauchy-Schwarz the result is at most
$$\left(\sum_i|v_{i+d}-v_i|^2\right)^{1/2}\left(\sum_k|v_{k+e}-v_k|^2\right)^{1/2}\leq\frac{2K}{\ln(R/r)}$$
because $d,e$ are bonds in the planes. Thus the total cost goes to $0$ when $R\to\infty$, as desired. In the neighborhood of the empty place the vectors $v_i$ are constant in each plane, so the missing bonds do not change this computation. So the supremum is the same for $S$ and $S'$.

For the states made of planes, with the axes $x,y,z$, we obtain in this way 3 numbers. But the collinear state $(-1)^xu$ is made of planes in the directions $y$ and $z$, and the same holds for the other axes, so these 3 numbers are equal. Consider now a mixture. By the above we can replace its vectors by $u_z=(-1)^zu$, with $u$ being fixed, and since $(-1)^{x+z}=(-1)^y$, we obtain the state
$$\left(\alpha(-1)^{x+z}u,\,\beta(-1)^yb_x\right)=(-1)^y(\alpha u,\,\beta b_x)$$
which is made of planes in the direction $x$. So we obtain again the same number.
\end{proof}

Thus with $A=0$, and regarding the energy, an empty place does not see the difference between the collinear states, the planes having various directions, and the mixtures. So we can use the most convenient state for finding a lower bound, and we obtain:

\begin{proposition}
For $J>0$ and $A=0$, around an empty place in any state made of planes, or in any mixture, and in particular in a collinear state, one can gain at least $1.2\,JS^2$.
\end{proposition}

\begin{proof}
By Theorem 6.2 it is enough to find one state, and a modification with this gain. The program {\tt mixture.py} uses the mixtures with $\beta=1/2$, and with $b_x$ being the signs $++--$, and it finds such a modification, by moving the 2778 spins at distance at most 11, and by choosing the vectors $u_z$ too. The results are in the files {\tt mixture.txt} and {\tt angles.txt}, and the program {\tt check.py} reads them, normalizes the spins, and computes the gain by summing the energies of all the bonds which change, which gives $1.2065$. The errors in this sum are of order $10^{-10}$, so this is a proof of the bound.
\end{proof}

Here are the gains for several states, in units of $JS^2$, as functions of the biggest distance $R$ for the spins that we move, found with the programs {\tt mixture.py} and {\tt gains.py}:

\begin{center}
\begin{tabular}{|l|c|c|c|c|}
\hline
$R$&5&8&11&17\\
\hline
$A=0$, collinear of type I&0.08&0.23&0.30&0.39\\
\hline
$A=0$, best planes&1.06&1.13&1.14&1.16\\
\hline
$A=0$, mixture with $\beta=1/2$, type III&1.11&1.18&1.21&1.23\\
\hline
$A=0$, 3 axes, type III&0.92&0.93&0.93&0.93\\
\hline
$A=0.2J$, collinear of type I&0.01&0.07&0.11&0.14\\
\hline
$A=0.2J$, 3 axes, type III&0.90&0.91&0.91&0.91\\
\hline
\end{tabular}
\end{center}

\smallskip

These are lower bounds for the best gains, since we can miss the best minimum. By Theorem 6.2 the first 3 lines have the same limit, which is at least 1.2, but for the collinear state this can be seen only for an enormous $R$, because the cost of turning a plane is like $1/\ln R$. So, in practice, the collinear states gain less, even for $A=0$. When $A>0$, turning a plane by a finite angle has a cost which is proportional to its area, and the collinear states gain much less in these computations. This is in agreement with the results of Henley \cite{he1}.

\section{Many empty places}

We have so far lower bounds for the gains. For the upper bounds we write the energy as a sum of squares. For a tetrahedron $T$ we denote by $S_T$ the sum of its spins, and we set
$$F_T=J|S_T|^2+A\sum_{(ij)}(S_i^\gamma+S_j^\gamma)^2$$
with the sum over the 6 bonds of $T$, with $\gamma$ being their axes, and with the spins at the empty places being 0.

\begin{proposition}
For any configuration of classical spins at random places with concentration $p$, the energy per place is $-2(J+A)S^2p+F/4$, with $F$ being the sum of the numbers $F_T$, per place.
\end{proposition}

\begin{proof}
For a tetrahedron with $n$ spins, each of them belongs to 3 bonds, having the 3 different axes $\gamma$, so by computing as in the proof of Theorem 1.2, its energy is $(F_T-n(J+A)S^2)/2$. The total energy is half of the sum over the tetrahedra, and each spin belongs to 8 of them, which gives the formula.
\end{proof}

For the full crystal all the numbers $F_T$ can be 0. Around an isolated empty place, this is not possible, and we can estimate the minimum of their sum by duality, as follows:

\begin{theorem}
For any $J,A\geq0$, and around an isolated empty place, the sum of the numbers $F_T$ over the tetrahedra at distance at most $8$ is at least $(0.92J+6A)S^2$. Thus, one cannot gain around it more than the energy $(1.77J+0.5A)S^2$.
\end{theorem}

\begin{proof}
We can assume $S=1$, and that the empty place is $0$, with no other empty place in the tetrahedra that we use. There are 2176 tetrahedra whose centers are at distance at most 8 from it, containing 1432 spins. The sum of the numbers $F_T$ is a quadratic form, which does not mix the 3 components of the spins. Suppose that we have numbers $m_i$ such that
$$\sum_TF_T\geq\sum_im_i|S_i|^2$$
for any vectors $S_i$. Then, for spins of length 1, the sum is at least $\sum_im_i$. To check such an inequality we must see that 3 matrices of size 1432 are positive, and if $m_i$ depends only on the 3 coordinates of $i$ up to signs and permutations, one matrix is enough. The file {\tt multipliers.txt} contains such numbers, for $J=1,A=0$ and for $J=0,A=1$. There are 52 of them in each case, and the program {\tt upper.py} computes the sums, which are bigger than $0.92$ and $6$, and checks that the matrices are positive, by finding their Cholesky decompositions. We have included a margin of $10^{-6}$ in $m_i$, which is much bigger than the rounding errors. Finally, by taking linear combinations we obtain the result for any $J,A$.

For the last assertion, without moving the spins the 8 tetrahedra containing the empty place have $|S_T|^2=1$, and in the other sum only the 3 bonds containing 0 contribute, with sum $|S_0|^2=1$. So their total contribution is $8(J+A)$, and we can gain at most
$$\frac14\left(8(J+A)-0.92J-6A\right)=1.77J+0.5A$$
by using Proposition 7.1.
\end{proof}

When there are few empty places, at random, most of them are far from the other ones, and the gains can be added. This leads to the following result:

\begin{theorem}
For classical spins with $J>0$ and $A\geq0$, with a concentration $q$ of empty places, and with $p=1-q$, the minimal energy per place is
$$E_q=-2(J+A)S^2p^2-g\,qS^2+O(q^2)\quad,\quad max\left(0.84J,0.4(J+A)\right)\leq g\leq1.77J+0.5A$$
with $g$ possibly depending on $q$. When $A=0$ we have $g\geq1.2J$.
\end{theorem}

\begin{proof}
For the bound $g\leq1.77J+0.5A$ we use the empty places having no other empty place at distance 20 or less, whose concentration is at least $q-Cq^2$. The sums in Theorem 7.2, for these places, contain different tetrahedra, and so
$$E_q\geq-2(J+A)S^2p+\frac14(0.92J+6A)qS^2-O(q^2)$$
by Proposition 7.1. Since $p=p^2+pq$, we obtain the result.

For the other bounds we start with the state in Theorems 5.3 and 5.4, or with a collinear state, when $A=0$. Each bond has energy 0 when one of its places is empty, so without moving the spins the energy per place is $-2(J+A)S^2p^2$. Around one empty place we can move finitely many spins, at distance at most $R$, and gain the energy in these statements. We do this around each empty place having no other empty place at distance $2R+4$ or less. These modifications do not interact, so the gains add up, and we obtain the result.
\end{proof}

For a given value of $A$ one can do better. On one hand, the program {\tt upper.py} uses multipliers adapted to some values of $A$. On the other hand, the program {\tt gains.py} moves all the spins at distance at most 8, for the states with 3 axes. Here is the result, in units of $J$:

\begin{center}
\begin{tabular}{|l|c|c|c|c|c|}
\hline
$A/J$&0&0.065&0.2&0.38&1\\
\hline
3 axes, type I&0.919&0.900&0.899&0.933&1.147\\
\hline
3 axes, type III&0.930&0.910&0.908&0.941&1.154\\
\hline
Upper bound for $g$&1.768&1.371&1.220&1.179&1.297\\
\hline
\end{tabular}
\end{center}

\smallskip

So, for the values of $A$ in section 1, which are between $0.065J$ and $0.38J$, the gain is known quite precisely. The difference between the types I and III is small, but there is more here. The program {\tt signs.py} computes the average gain over all the positions of the empty place, for 7 choices of the signs $a_x$, having period at most 6, and for the same choices for $b_y,c_z$. Among these 343 states with 3 axes, the best ones are those with all the signs $++--$, for $A=0$, for $A=0.2J$, and for $A=J$. So the empty places seem to prefer the type III, which is the type of K$_2$IrCl$_6$.

This can be made precise, by adding a coupling $J_2S_iS_j$ between second neighbors, which are at distance 2. When $J_2>0$ this selects the type III, and we have:

\begin{theorem}
Consider classical spins with $J>0$, $A>0$, and with a coupling $J_2$ between second neighbors, with $0<J_2<(J+A)/2$. Then, for $q\to0$, the minimal energy per place is
$$E_q=-\left(2(J+A)-J_2\right)S^2p^2-g\,qS^2+o(q)$$
with $gS^2$ being the supremum of the energies gained by moving finitely many spins around a single empty place, over all the states of type III.
\end{theorem}

\begin{proof}
We can assume $S=1$, and we put $S_i=0$ at the empty places. Besides the tetrahedra, we use the octahedra. Their centers are the points $o=(x,y,z)$ with $x+y+z$ odd, and for each axis $a$ we denote by $D_a$ the sum of the 2 spins next to $o$ in the direction $a$. We set
$$G_o=J\Big|\sum_aD_a\Big|^2+A\sum_\gamma\left((D_\gamma^\gamma)^2+\Big(\sum_{a\neq\gamma}D_a^\gamma\Big)^2\right)$$
Each spin belongs to 6 octahedra, each pair of neighbors to 2 of them, and each pair of second neighbors to one. By expanding the squares, $\frac14\sum_oG_o$ is the energy for the coupling $J_2=(J+A)/2$, plus $\frac32(J+A)$ times the number of spins. For $A=0$ such octahedra were used in \cite{bip}. Now let $t=2J_2/(J+A)$, which is between 0 and 1. By combining this with Proposition 7.1, the energy is $-e$ times the number of spins, with $e=2(J+A)-J_2$, plus
$$\Phi=\frac{1-t}{4}\sum_TF_T+\frac t4\sum_oG_o$$
This is a sum of positive terms, each of them depending only on a few neighboring spins. These terms control the squares $(S_i^\gamma+S_j^\gamma)^2$, for the bonds with axis $\gamma$ and for the second neighbors in the direction $\gamma$, and conversely, they are controlled by them. For the full crystal, if $\Phi=0$ then the numbers $F_T$ are 0, which gives the states in Theorem 1.2, and the squares for the second neighbors are 0, which gives $a_{x+2}=-a_x$, and so on, so we have a state of type III. Conversely, for these states we have $\Phi=0$.

Consider a single empty place, at $0$, and let $m_R$ be the minimum of the sum of the terms of $\Phi$ at distance at most $R$ from it. This increases with $R$, and is bounded, so it has a limit $m$. By using this for the empty places having no other one at distance $2R+10$ or less, we obtain $E_q\geq-ep+m_Rq-O(q^2)$ for any $R$, and since $p=p^2+pq$, the coefficient of $-q$ is at most $e-m$. Here $q\to0$ comes first, and then $R\to\infty$. In the other sense, for a state of type III we have $\Phi=e$ when we do not move the spins, and all the empty places are equivalent, up to reflections and changes of sign of the components. So, as in the proof of Theorem 7.3, the result will follow if we find, for any $\varepsilon>0$, a modification of a state of type III, moving finitely many spins, and with $\Phi\leq m+\varepsilon$.

By compactness there is a configuration $S$ on the full crystal without $0$, with $\Phi\leq m$. Let us study its component $z$. We write $S_i^z=(-1)^xt_zh_i$, with $t_z$ being the signs $++--$ of type III. The places with $z$ even form a crystal, and by using the above squares, the sum of the numbers $(h_i-h_j)^2$ over its neighbors is at most a constant times $\Phi$, and the same holds for $z$ odd. Let $D_r$ be the part of this sum which is at distance between $r/2$ and $8r$, so that $D_r\to0$, and let $c_r$ be the average of $h$ for $r\leq|i|\leq4r$. By the inequalities of Poincar\'e and Sobolev in dimension 3, which hold on such regions with constants not depending on $r$, we have
$$\sum_{r\leq|i|\leq4r}|h_i-c_r|^2\leq Cr^2D_r\quad,\quad\max_{r\leq|i|\leq4r}|h_i-c_r|\leq C\sqrt{D_r}$$
By comparing the regions for $r$ and $2r$, which have about $r^3$ places in common, we obtain $|c_r-c_{2r}|^2\leq C(D_r+D_{2r})/r$. Thus $c_r$ has a limit $c$ for $r=2^n$, with $r|c_r-c|^2\to0$, and the above sum and maximum still go to 0 with $c$ instead of $c_r$, after dividing the sum by $r^2$. We have such limits for the 3 components, and for the 2 parities in each case. Since the spins have length 1, these limits define a state $\sigma$ with spins of length 1, and with $\Phi=0$, so a state of type III, with weights $\alpha,\beta,\gamma$.

We can now cut $S$ at a big distance $r$, and replace it with $\sigma$. Let $\theta_i$ be 0 for $|i|\leq r$, and $\pi/2$ for $|i|\geq2r$, and depending linearly on $|i|$ between them. We replace each $h_i$, whose limit is $\pm\gamma$, by
$$h_i'=\pm\sqrt{h_i^2\cos^2\theta_i+\gamma^2\sin^2\theta_i}$$
with the sign of $h_i$, and we do the same for the other components. The new spins have length 1, because $\alpha^2+\beta^2+\gamma^2=1$. When $\gamma>0$ the signs of $h_i$ and of its limit are the same, for $r$ big. When $\gamma=0$ we have $h_i'=h_i\cos\theta_i$. In both cases, since $|h_i'|$ is the length of the vector $(h_i\cos\theta_i,\gamma\sin\theta_i)$, we obtain
$$|h_i'-h_j'|\leq|h_i-h_j|+2|\theta_i-\theta_j|\cdot\big||h_j|-\gamma\big|$$
Thus, the sum of the terms of $\Phi$ in the region $r\leq|i|\leq2r$ is at most a constant times $D_r$, plus $r^{-2}$ times the sum of the numbers $(|h_i|-\gamma)^2$, and this goes to 0. Since outside this region we have $S$ or $\sigma$, we obtain $\Phi\leq m+\varepsilon$ for $r$ big, as desired.
\end{proof}

The condition on $J_2$ is the best possible one, because for $J_2>(J+A)/2$ the state $(-1)^{(x+y+z)/2}u$, called of type II, has energy $-3J_2S^2$ per atom, which is smaller.

The number $g$ can be computed, because it involves only one empty place, and the weights $\alpha,\beta,\gamma$. This is done by the program {\tt single.py}. For the lower bounds it moves the spins at distance at most 9, in the states of type III. It also minimizes the sum of the terms of $\Phi$ at distance at most 8, with no condition at the border, and finally it computes upper bounds by duality, as in Theorem 7.2, by using the numbers in the file {\tt second.txt}. Among the weights that we tested, the equal ones always gave the biggest gain, and here are the results, in units of $J$:

\begin{center}
\begin{tabular}{|l|c|c|c|c|}
\hline
$A/J$&0.065&0.2&0.2&0.38\\
\hline
$J_2/J$&0.015&0.02&0.045&0.05\\
\hline
Lower bound for $g$, equal weights&0.900&0.896&0.884&0.916\\
\hline
Gain found for the weights $(1,1,0)/\sqrt2$&0.636&0.630&0.627&0.640\\
\hline
Estimate with a free border&0.901&0.898&0.885&0.918\\
\hline
Upper bound for $g$&1.179&1.110&1.086&1.078\\
\hline
\end{tabular}
\end{center}

\smallskip

The estimate is the smallest sum found by starting from type III, and from random spins. With the true minimum instead we would have an upper bound for $g$, so this is not a proof, but the agreement with the first line is very good. So, with $J_2>0$, each empty place should gain about $0.9JS^2$, by turning the spins, in a state of type III with 3 axes. For the collinear state in K$_2$IrCl$_6$, the biggest gain that we found in these cases is $0.06JS^2$.

The lower bounds for $g$ hold for spins $1/2$ too, with $S^2=1/4$, because a classical state gives a state of the quantum system, having the same energy. Here is also a result about the collinear configurations, where the signs can be adapted to the empty places:

\begin{proposition}
For any configuration where all the spins are of the form $\pm Su$, with $u$ being a unit vector, the energy per place is at least $-2(J+A)S^2p^2(1+2q^2)$.
\end{proposition}

\begin{proof}
For 3 spins $\pm Su$ in a tetrahedron, the sum of the 3 products of signs is at least $-1$, and the 3 bonds have different axes, so the energy is at least $-JS^2-A(u_x^2+u_y^2+u_z^2)S^2=-(J+A)S^2$. With $2$ and $4$ spins the energy is at least $-(J+A)S^2$ and $-2(J+A)S^2$. By summing over the tetrahedra, the energy per place is at least
$$-(J+A)S^2(2p^4+4p^3q+6p^2q^2)=-2(J+A)S^2p^2(p^2+2pq+3q^2)$$
and since $p+q=1$, this is the number in the statement.
\end{proof}

Thus, when the spins remain collinear there is no gain at the first order in $q$, so for $q$ small the ground states are not collinear configurations. This does not exclude an order which is collinear at long distances, with the spins being turned only around the empty places.

Let us see now what happens when $q$ is not very small. The program {\tt minima.py} starts with one of the states of section 1, or with random spins, adds some noise, and finds a minimum of the energy. We have checked that these are true minima, the matrix of the second derivatives having only positive eigenvalues. Here are the gains, with $A=0.2J$, in units of $JS^2$ and for each empty place, compared with the energy without moving the spins, for 256 places, and with averages over 20 crystals. The error is about $0.03$:

\begin{center}
\begin{tabular}{|l|c|c|c|c|c|}
\hline
$q$&0.02&0.05&0.1&0.15&0.2\\
\hline
Starting from type I, 1 axis&0.92&0.88&0.90&0.85&0.77\\
\hline
Starting from type III, 1 axis&0.93&0.88&0.92&0.84&0.76\\
\hline
Starting from type I, 3 axes&0.94&0.89&0.90&0.84&0.76\\
\hline
Starting from type III, 3 axes&0.94&0.87&0.89&0.82&0.76\\
\hline
Starting from random spins&0.89&0.88&0.89&0.85&0.76\\
\hline
\end{tabular}
\end{center}

\smallskip

All the starting points give comparable energies, and the minima have a common property. If we look at the average of $S_iS_i^t$, which is a matrix having trace $S^2$, its smallest eigenvalue is, in average over the crystals, between $0.23S^2$ and $0.30S^2$, in all the cases, while for a collinear state it is 0, and for a state using the 3 axes in an equal way it is $S^2/3$. So, in these crystals, which are small, the minima that we find are far from being collinear, already for $q=0.02$. On the other hand, the order of type III remains strong when starting from a state of type III with 3 axes, up to $q=0.2$, and the random spins do not find it. So there are many local minima with comparable energies, and we do not know which ones are the best. We refer to Ching and Huber \cite{chu} for the first computations of this type, and to Wengel, Henley and Zippelius \cite{whz} for the spins with one axis, where there is a spin glass below $p=0.75$.

\section{Quantum against empty places}

For quantum spins there is another effect. By the theory of spin waves, the energy per place of a minimum of the classical energy is, when $S$ is big,
$$E=S^2e+S(e+\zeta)\quad,\quad\zeta=\frac{1}{2N}\sum_k\omega_k$$
with $S^2e$ being the classical energy, and with $S\omega_k$ being the energies of the waves. The sum $e+\zeta$ depends on the state, and for the full crystal the states with 1 axis win, as found in \cite{he1}, \cite{szz}. By using the program {\tt manifold.py}, we obtain the following values of $e+\zeta$, in units of $J$:

\begin{center}
\begin{tabular}{|l|c|c|c|c|c|c|}
\hline
&\multicolumn{3}{c|}{Type I}&\multicolumn{3}{c|}{Type III}\\
\hline
&1 axis&2 axes&3 axes&1 axis&2 axes&3 axes\\
\hline
$A=0$&$-0.488$&$-0.407$&$-0.371$&$-0.491$&$-0.411$&$-0.368$\\
\hline
$A=0.065J$&$-0.457$&$-0.379$&$-0.346$&$-0.459$&$-0.386$&$-0.348$\\
\hline
$A=0.2J$&$-0.429$&$-0.352$&$-0.317$&$-0.431$&$-0.360$&$-0.324$\\
\hline
\end{tabular}
\end{center}

\smallskip

There are several choices of signs with the same type. Here, for the type I the states with 2 and 3 axes are $S(s_z,0,s_x)/\sqrt2$ and $S(s_y,s_z,s_x)/\sqrt3$, with $s_t=(-1)^t$. For the type III they are $S(t_x,0,t_z)/\sqrt2$ and $S(t_x,t_y,t_z)/\sqrt3$, with $t_x=(-1)^{[x/2]+y}$, $t_y=(-1)^{[y/2]+z}$ and $t_z=(-1)^{[z/2]+x}$.

So here 1 axis is better than 2 axes, and 2 axes are better than 3 axes, which is the opposite of what we had for the empty places, in small regions. This has a simple explanation, going back to \cite{he1}, \cite{lhe}. A quantum spin fluctuates in the directions which are perpendicular to it, and 2 neighbors gain the most when these directions are the same, so when they are collinear. The field left by an empty place is useful only when it is perpendicular to the neighbors.

It is tempting to compute $e+\zeta$ for the collinear states with empty places, and to compare. However, by Theorem 6.1 these states are not minima of the classical energy, so the quadratic theory of the waves has no ground state, and the result depends on how we treat the unstable waves. We have seen in the previous section that the true minima are quite different. For big spins there is an argument which avoids this problem, by using the coherent states. We denote by $|\Omega\rangle$ the product of the coherent states of the spins, in the directions $\Omega=(\Omega_i)$. The ground states $\rho$ give then probability measures $\mu$ on the configurations, with density proportional to $\langle\Omega|\rho|\Omega\rangle$.

\begin{theorem}
Consider spins $S$ with $J>0$ and $A\geq0$, on a big crystal with a concentration $q$ of empty places, and let $\mu$ be the measure of a ground state. For a tetrahedron $T$ with exactly $3$ spins, let $d_T(\Omega)$ be the minimum, over the unit vectors $u$ and the signs, of the average of the $3$ numbers $|\Omega_i\pm u|$. Then the average of $d_T$, over these tetrahedra and with respect to $\mu$, is at least
$$\frac{1}{60}-\frac{1}{6q(S+1)}-O(q)$$
and so for $q$ small and $S\geq20/q$ it is at least $1/121$.
\end{theorem}

\begin{proof}
Let $\mathcal E(\Omega)$ be the classical energy per place, for spins of length 1, and let $e_q$ be its minimum. By a well-known computation of Lieb \cite{lie}, each spin operator is $S+1$ times the average of $\Omega_i|\Omega_i\rangle\langle\Omega_i|$, suitably normalized, and for a product of different spins these formulas can be multiplied, so the energy per place of the ground state is
$$E=(S+1)^2\int\mathcal E(\Omega)d\mu(\Omega)$$
On the other hand, by using the coherent state of a classical minimum we have $E\leq S^2e_q$. Since $e_q\geq-2(J+A)$, we obtain in this way
$$\int\mathcal E\,d\mu\leq e_q+\left(1-\frac{S^2}{(S+1)^2}\right)2(J+A)\leq e_q+\frac{4(J+A)}{S+1}$$
In a tetrahedron $T$ with 3 spins, the energy is at least $-(J+A)$ when they are collinear, as we saw in the proof of Proposition 7.5. Each spin belongs to 2 of the 3 bonds, so when moving the spins by $\delta_i$ the energy changes by at most $2(J+A)\sum|\delta_i|$, and so it is always at least $-(J+A)(1+6d_T)$. For the other tetrahedra the bounds in that proof hold for any spins. Thus, with $D$ being the sum of the numbers $d_T$, per place, we have
$$\mathcal E(\Omega)\geq-2(J+A)p^2(1+2q^2)-3(J+A)D(\Omega)$$
and by Theorem 7.3 we have $e_q\leq-2(J+A)p^2-0.4(J+A)q+O(q^2)$. By combining these inequalities we obtain
$$\int D(\Omega)d\mu(\Omega)\geq\frac{0.4q}{3}-\frac{4}{3(S+1)}-O(q^2)$$
There are $8p^3q$ tetrahedra with exactly 3 spins, per place, and by dividing by $8q$ we obtain the formula in the statement. With $S\geq20/q$ the second term is at most $1/120$, and this gives the last assertion.
\end{proof}

Here it is important to look close to the empty places. For any state, the directions $\Omega_i$ have a spread of order $1/\sqrt S$ around their averages, coming from the coherent states, and when $S\geq20/q$ and $q\to0$ this goes to 0, while the bound $1/121$ does not. So the theorem detects spins which are really turned. But it says nothing about the order at long distances, which could still be collinear.

Regarding this question, we can only give a rough comparison. By taking $S$ times the difference in the above table, and $S^2q$ times the gain of the states with 3 axes, these are equal for a concentration of about $0.12/S$, for $A=0.2J$ and for the type III. The same scale $1/S$ was found by Maryasin and Zhitomirsky \cite{mzh} for the triangular crystal. For $S=1/2$ this would be above 20\%, where all these approximations are not reliable, and the empty places also reduce the quantum effect itself. So, for spins $1/2$ we can only say that the collinear order should survive for small $q$, and that it is not clear what happens at $q$ of order 10\% or 20\%.

\section{The iridium salts again}

In K$_2$IrCl$_6$ the spins should be along one axis, with the order being of type III, and with some order of type I too, the ratio of the 2 phases being about 11\% in \cite{wtr}. A mixed crystal K$_2$(Ir,Pt)Cl$_6$ can be grown for any concentration, in principle, since the 2 salts have the same crystal, and almost the same parameter. The crystals with little iridium were studied a lot, but we did not find measurements with $q$ between 0 and $1/2$. Our results suggest the following:

\begin{enumerate}
\item For $p=1/11$, the susceptibility should be close to that of free spins, multiplied by a number between 0.36 and 0.40, between 0.5 K and 1.6 K, and about 60\% of the entropy should be removed at these temperatures.

\item Near the threshold $p_c=0.1992$ the finite clusters still have, at low temperature, an entropy which is at least 9\% of the maximal one, when neglecting $J_2$.

\item For $q$ small, the order should remain of type III, with 1 axis, and the ordering temperature, which is 3.1 K, should go down. Each empty place increases the energy by $4(J+A)S^2$, which is $J+A$, minus what is gained by turning the other spins.

\item For bigger $q$, the spins should leave the axis, and the order, if any, should use several axes. This can be seen with polarized neutrons, as in \cite{wtr}, by measuring the components of the spins.
\end{enumerate}

The last 2 points come from a competition. For classical spins, and with $J_2>0$ small, the energies are given by Theorem 7.4, with each empty place gaining about $0.9JS^2$ when there are 3 axes, and much less when there is only one, in our computations. The quantum fluctuations prefer 1 axis, and they should win for $q$ small. In both cases we have the type III, so only the number of axes changes.

Regarding the last point, one must distinguish a state with several axes from a mixture of domains with 1 axis, which is the usual difficulty, since the peaks seen with neutrons are at the same places. Another way would be to look at the nuclei of the empty places. The nucleus 195 of platinum has a spin $1/2$, without quadrupole moment, and it sits exactly where a spin is missing. With 1 axis, and without other empty places around, the fields of the neighbors are all along this axis, and if the neighbors turn towards the direction of the missing spin, the field changes. This requires a good knowledge of the coupling between this nucleus and the neighbors, and is related to the problems in \cite{cba}.

There are other salts having the same crystal. In the potassium salt we can replace the chlorine by bromine, or the potassium by other ions, or the iridium by rhenium. The ion Re$^{4+}$ has a spin $3/2$, coming from 3 electrons.

For a spin $S$, and with $A=0$, the computation in Proposition 1.1 gives $\theta=4S(S+1)J$, which is $15J$ for $S=3/2$, and so $J\simeq3.0$ K for the cesium salt Cs$_2$ReCl$_6$, and $J\simeq6.2$ K for the rubidium one. These 2 salts are good for a comparison with iridium, because in the rough comparison of the previous section the concentration is 3 times smaller for $S=3/2$ than for $S=1/2$. However, the ratio $\theta/T_N$ is smaller for them, and it was suggested in \cite{bkp} that the couplings with further neighbors are important for the order. Also, we did not find the type of this order. The data is from \cite{bkp}, \cite{kps}, \cite{msf}, \cite{owe}, \cite{rjl}:

\begin{center}
\begin{tabular}{|l|c|c|c|c|c|}
\hline
&Spin&Crystal at low temperature&$\theta$ (K)&$T_N$ (K)&$\theta/T_N$\\
\hline
K$_2$IrCl$_6$&$1/2$&Cubic&42.6&3.1&13.7\\
\hline
(NH$_4)_2$IrCl$_6$&$1/2$&Cubic at 300 K&20&2.2&9\\
\hline
K$_2$IrBr$_6$&$1/2$&Distorted below 180 K&&11.4&\\
\hline
Cs$_2$ReCl$_6$&$3/2$&Cubic&45.5&9.4&4.8\\
\hline
Rb$_2$ReCl$_6$&$3/2$&Cubic&92.7&15.0&6.2\\
\hline
K$_2$ReCl$_6$&$3/2$&Distorted below 111 K&112&12&9.3\\
\hline
\end{tabular}
\end{center}

\smallskip

Further couplings can change the choice between the types I and III, and the ordering temperature. But as long as they depend only on the scalar products $S_iS_j$, and not on the direction, they cannot fix the number of axes by themselves. This was noticed in \cite{wtr}, as a consequence of the cubic symmetry, and here is the result, with a direct proof:

\begin{theorem}
Consider classical spins in the full crystal, with $A\geq0$, and with any additional couplings $J_rS_iS_j$ which depend only on the distance between $i,j$, and have finite range. Then all the states of type I in Theorem $1.2$ have the same energy, which does not depend on $\alpha,\beta,\gamma$, and the same holds for the states of type III.
\end{theorem}

\begin{proof}
In these states each of the 3 components is a wave, or a sum of 2 opposite waves, whose vector is determined by the type, up to the symmetries of the cube. The couplings $J,J_r$ are scalar products, and $A$ acts on each of the components separately, so the energy is the sum of the energies of the components. By the symmetries of the cube these are the same number, multiplied by $\alpha^2,\beta^2,\gamma^2$. Since $\alpha^2+\beta^2+\gamma^2=1$, the total energy does not depend on $\alpha,\beta,\gamma$.
\end{proof}

This is no longer true for couplings such as $(S_iS_j)^2$, which can choose the weights.
So, in all these salts the number of axes is decided by small effects, namely the quantum fluctuations, the temperature, the deformations of the crystal, and the empty places. We end with some questions:

\begin{question}
For spins $1/2$ with $J>0$, $A>0$ and $p_c<p<1$, does the infinite cluster have entropy at $T=0$? And when $A=0$, what is the exact value of this entropy?
\end{question}

With $A=0$ we know from Theorem 4.2 that the answer to the first question is yes. When $A>0$ we did not find such pieces attached by one vertex, with at most 5 spins, but there could be bigger ones. In any case there are parts of the infinite cluster with an odd number of spins, connected to the rest by very few bonds, so the entropy should go slowly to its limit.

\begin{question}
What is the limit for $q\to0$ of the number $g$ in Theorem $7.3$, when $J_2=0$? Is it given again by a problem with a single empty place?
\end{question}

With $J_2=0$ and $A>0$ the signs $a_x,b_y,c_z$ of the planes are arbitrary, and they can be adapted to the empty places. Around a single one it is better to have 3 axes, with the 3 planes containing the empty place having the signs opposite to those of the other planes, which for $A=0.2J$ gives $1.18J$ instead of $0.91J$. But a plane contains other empty places, at distance $1/\sqrt q$, and so one must compare this gain with the cost of changing the signs, or the weights, at this distance. What we know is that the limit of the number $g$ in Theorem 7.4 for $J_2\to0$ is the best gain $g_0$ around a single empty place, for the states of type III and with $J_2=0$. Indeed, for each finite modification the gain is an affine function of $J_2$, so $g$ is a convex function of $J_2$ up to $J_2=0$, as a supremum of such functions, and it is bounded. By repeating a finite modification, $g_0$ is also a lower bound for the limit in the question.

\begin{question}
For classical spins with $J>0$, $A\geq0$, and with a small concentration of empty places, is there an order at low temperature, and which one? What about the spins $1/2$?
\end{question}

For a collinear order in the planes, an empty place acts on the next plane as a random field along an axis, which has both signs. By the argument of Imry and Ma \cite{ima}, a random field destroys the order in low dimensions, and for fields in all directions explicit bounds were found by Dario, Harel and Peled \cite{dhp}, and used in \cite{cba}. But with a field along one axis the spins can choose the perpendicular directions, and the order can survive. The choice between the 3 axes of the cube is also influenced by the empty places, and this gives a random field too, acting on a discrete variable. In dimension 3 a weak field of this type should not destroy the order. So the answer could be yes for small $q$, when adding a small $J_2$.

Finally, for the full crystal with $A=0$ there is the question of finding the exact energy for spins $1/2$, between the bounds in Theorem 2.2. The types I and III differ only by $0.002J$ or so in our table, and at the next orders of the theory of spin waves the situation can change \cite{sgt}.

On the experimental side, the simplest thing would be to measure the heat capacity of crystals K$_2$(Ir,Pt)Cl$_6$ with $q$ being 5\%, 10\% and 20\%, which gives the ordering temperature as a function of $q$. Together with the neutrons, this could decide between 1 axis, several axes, and a spin glass.

\end{document}